\documentclass[12pt]{article}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage[letterpaper,top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[affil-it]{authblk}
\usepackage[titles]{tocloft}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{
  pdftitle={Dyadic rotations and finite braid images in weakly integral braided fusion categories},
  pdfauthor={Zhenyu Sun},
  pdfsubject={Mathematics Subject Classification (2020) 18M20, 20F36, 14D07, 20G25},
  pdfkeywords={property F, weak integrality, cyclic rotation, Hodge structures, formal codegrees}
}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\doi}[1]{\mbox{\textsc{doi}~\href{https://doi.org/#1}{\nolinkurl{#1}}}}
\newcommand{\arxiv}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}}

\newcommand{\C}{\mathcal C}
\newcommand{\E}{\mathcal E}
\newcommand{\one}{\mathbf 1}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\id}{\mathrm{id}}
\newcommand{\coev}{\mathrm{coev}}
\newcommand{\FPdim}{\operatorname{FPdim}}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Rep}{\operatorname{Rep}}
\newcommand{\Vect}{\mathrm{Vec}}
\newcommand{\sVec}{\mathrm{sVec}}
\newcommand{\rk}{\operatorname{rk}_{f}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\ad}{\mathrm{ad}}
\newcommand{\M}{\mathcal M}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Conf}{\operatorname{Conf}}
\newcommand{\K}{\mathcal K}
\newcommand{\B}{\mathcal B}
\newcommand{\PF}{\mathsf F}
\newcommand{\Tr}{\operatorname{Tr}}

\title{Dyadic rotations and finite braid images\\in weakly integral braided fusion categories}
\author{Zhenyu Sun}
\date{December 13, 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove that every complex braided fusion category whose Frobenius--Perron dimension is an integer not divisible by four has property~F, so all its braid group representations have finite image. We compare ordinary fusion multiplicities with signed multiplicities defined by the parity of normalized Hodge degrees. In an odd-dimensional modular category, rotations of a regular polygon with~$2^k$ vertices give a congruence modulo~$2^{k+1}$ between the two vacuum coefficients of a tensor power. The resulting~$2$-adic limit determines the weight of a primitive idempotent and rules out cancellation between opposite parities. For slightly degenerate categories we prove a trace vanishing result for the transparent fermion and work in its orbit ring. We also prove that braid images are bounded at every finite place for any complex braided fusion category. Finiteness is therefore equivalent to unitarizability at every complex embedding.
\end{abstract}

\tableofcontents

\section{Introduction}
Let~$\C$ be a braided fusion category over~$\CC$. The braiding gives a representation of the braid group~$B_n$ on each tensor power~$X^{\otimes n}$. The category has \emph{property~F}, denoted by~$\PF(\C)$, if the image of
\begin{equation*}
 B_n\longrightarrow\End_{\C}(X^{\otimes n})^\times
\end{equation*}
is finite for every object~$X$ and every~$n\ge2$. Equivalently, for each ordered tuple of simple objects~$a_1,\ldots,a_n$ and every simple~$c$, the pure braid group~$P_n$ has finite image on~$\Hom(c,a_1\cdots a_n)$. Indeed, such a space occurs as a summand of the pure braid representation for~$X=\bigoplus_i a_i$. Conversely, expanding~$X$ into simples decomposes the pure action into finitely many such representations with multiplicities, and~$B_n/P_n$ is finite.

Write~$\Irr(\C)$ for representatives of the simple isomorphism classes and put
\begin{equation*}
 d_a=\FPdim(a)\,,\qquad D=\FPdim(\C)=\sum_{a\in\Irr(\C)}d_a^2\,.
\end{equation*}
We call~$\C$ \emph{weakly integral} if~$D$ is an integer and \emph{integral} if every~$d_a$ is an integer. Naidu and Rowell~\cite[Conjecture~2.3]{NR} conjectured that property~F is equivalent to weak integrality. The implication from property~F to weak integrality is treated in~\cite{Pivotal}. We study the converse.

Green and Nikshych~\cite[Theorem~7.2]{GNik} proved property~F for weakly group-theoretical braided fusion categories. A criterion in terms of generators gives property~F, in particular, for weakly integral categories generated by simple objects of dimension less than seven~\cite{Cores}. Our hypothesis concerns only the total dimension and places no bound on the dimensions of the generators.

\begin{theorem}\label{thm:dyadic}
Let~$\C$ be a complex braided fusion category. If~$D$ is an integer and~$4\nmid D$, then~$\C$ has property~F.
\end{theorem}

The same conclusion holds for a weakly integral~$\C$ if~$4\nmid\FPdim(\C_{\ad})$, or if all simple dimensions in the adjoint subcategory~$\C_{\ad}$ are odd integers (Corollary~\ref{cor:adjoint} and Theorem~\ref{thm:oddlabels}). When~$D=4u$ with~$u$ odd, the result also holds if~$\C$ is not integral or if its M\"uger center has even dimension (Corollaries~\ref{cor:adjoint} and~\ref{cor:evencenter}).

\paragraph{From finiteness to a question about parity.}
The proof separates the finite and archimedean places of a number field of definition. At finite places we prove boundedness without any dimension hypothesis (Theorem~\ref{thm:places}). By Corollary~\ref{cor:infinity} it remains to find an invariant positive definite form at each complex embedding.
We work at one complex embedding at a time. Godfard's results~\cite{Hodge,God} give semisimplicity of the pure braid representations and compatible variations of Hodge structure on the genus-zero blocks. After normalizing the degrees by reflection, we prove that the three-point degrees are integers. The key estimate compares the projection onto the unit channel with orthogonal projections for the Hodge metrics. Sections~\ref{sec:mirror} and~\ref{sec:integer} then reduce unitarizability to a comparison between the ordinary product~$\star_+$ and the product~$\star_-$ that counts odd degrees with a minus sign.

\paragraph{Why powers of two occur.}
Suppose first that~$\C$ is modular and~$D$ is odd. Let~$R=\bigoplus_a d_a a$ be the regular object and~$\tau$ the unit coefficient. We obtain
\begin{equation}\label{eq:intro}
 \tau(R^{\star_- 2^k})\equiv\tau(R^{\star_+ 2^k})
 =D^{2^k-1}\pmod{2^{k+1}}\qquad(k\ge1)\,.
\end{equation}
Two degenerations of a configuration of marked points compute the same trace in two ways, by fusing labels and by pairing the traces on two circles. For rotations of order a power of two, odd formal codegrees and positivity at every cyclotomic embedding force the Gram matrix in the simple basis to be the identity. The odd-degree part of the vacuum block consequently has trace zero on every nonidentity rotation. Averaging shows that the dimension of this odd part is divisible by~$2^k$. The difference of the two vacuum coefficients is twice that dimension, which gives~\eqref{eq:intro}.

Modulo two, signed multiplication by~$R$ has matrix~$dd^T$ with~$d^Td=D$ odd. Its dyadic powers converge over the~$2$-adics to a rank-one projector. Congruence~\eqref{eq:intro} fixes the unit entry of that projector at~$1/D$. The corresponding character attains the dimension bound on every simple object. This rules out cancellation between opposite parities and forces the normalized grading to be concentrated in degree zero.

\paragraph{The center and the arithmetic step.}
The M\"uger center~$\C'$ consists of the objects whose double braiding with every object is the identity. We call~$\C$ nondegenerate if~$\C'\simeq\Vect$ and slightly degenerate if~$\C'\simeq\sVec$, the symmetric category of super vector spaces. In the second case we combine the unit and the transparent fermion in a single orbit. Sections~\ref{sec:ring}--\ref{sec:limit} treat both cases, including a vanishing result for the trace with fermionic output. The relation~$f=\one$ is imposed only in the two fusion rings.

Section~\ref{sec:end} uses central de-equivariantization and the splitting theorem of Chakravarthy, Czenky and Plavnik~\cite{CCP} to finish the reduction. Section~\ref{sec:variance} gives two criteria for the vanishing of the grading when the dyadic limit no longer isolates a character. The implication from weak integrality to property~F remains open in general.

\section{Reflection and the Hodge grading}\label{sec:mirror}
Fix a complex embedding of the field of definition and suppose for now that~$\C$ is ribbon. We work with the genus-zero functor of~$\C$. We write tensor products by juxtaposition and suppress the associativity and duality isomorphisms. For simple labels define
\begin{equation*}
 V(c;a_1,\dots,a_n)=\Hom(c,a_1\cdots a_n),\qquad
 U_{ab}^c=V(c;a,b)\,.
\end{equation*}
A sewing map decomposes a block as a direct sum of tensor products over the possible labels at a node. By Godfard's existence and uniqueness theorem~\cite[Definition~3.15 and Theorem~3.19]{Hodge}, these blocks carry polarizable complex variations of Hodge structure of weight zero, compatible with sewing, permutations and the vacuum. The only freedom is a shift for each simple label. Write degree~$p$ for type~$(p,-p)$, where initially~$p\in\Q$.

We use the shift~$s$ with~$s(\one)=0$ that adds~$\sum_i s(a_i)-s(c)$ to degrees on~$V(c;a_1,\ldots,a_n)$. This corresponds to translation by~$(-s,s)$ in the convention of~\cite[Definition~2.13, Remark~3.12 and Proposition~3.18]{Hodge}. The minus sign at the output follows by sewing the two-point line,
\begin{equation*}
 V(c;a_1,\ldots,a_n)\otimes V(\one;c^*,c)
 \simeq V(\one;c^*,a_1,\ldots,a_n)\,.
\end{equation*}
The two orders of the two-point line have the same degree by permutation. Choose the shift at both~$c$ and~$c^*$ to be minus half this degree. All two-point lines now have degree zero, so moving a label across the output and dualizing it preserves degrees. The remaining shifts satisfy~$s(c^*)=-s(c)$.

\begin{lemma}[Mirror pairing]\label{lem:mirror}
There is a unique choice of the remaining shifts for which the perfect bilinear pairing
\begin{equation}\label{eq:dual}
 U_{ab}^c\times U_{b^*a^*}^{c^*}\longrightarrow\CC,\qquad
 (f,g)\longmapsto f^*g\in\End(c^*)=\CC\,,
\end{equation}
pairs equal degrees and vanishes on unequal degrees. Here~$f^*$ is the rigid linear dual. The same assertion holds for a word~$L$ in place of~$ab$ at mutually reflected configurations, with the factors of~$L^*$ in reverse order. This normalization restricts to the corresponding normalization on every ribbon fusion subcategory.
\end{lemma}
\begin{proof}
Let~$\iota(z)=-\bar z$. Reflect the configuration, take the dual labels in reverse order and the dual output, then take the complex linear dual of the resulting local system. The pairing of~$\Hom(c,L)$ with~$\Hom(c^*,L^*)$ identifies this system with the original one. Indeed, reflection sends a positive braid generator to the negative generator in the reversed position. Since~$(c_{a,b})^*=c_{a^*,b^*}$ under reversal of factors, the transports cancel,
\begin{equation*}
 (c_{a,b}f)^*\,c_{a^*,b^*}^{-1}g=f^*g\,.
\end{equation*}
The same cancellation holds for frame rotations because the twists of~$a$ and~$a^*$ have the same scalar.

Reflection respects insertion of configurations since~$\iota(x+uw)=\iota(x)+\bar u\,\iota(w)$. In particular it conjugates the smoothing parameter at each node. For a substitution~$f=(\bigotimes_i f_i)f_0$ and the corresponding reversed substitution for~$g$, mismatched intermediate labels give zero. For matching labels the pairing is~$(f_0^*g_0)\prod_i(f_i^*g_i)$. Thus the identification respects sewing and the vacuum, including on the boundary.

Antiholomorphic pullback interchanges the two Hodge indices and linear duality negates both, so at weight zero the combined operation keeps the index~$p$. This produces another Hodge structure on the same functor. By uniqueness up to shifts it differs by a shift~$s$, antisymmetric because the two-point normalization is unchanged. The reflected dual sends any such shift to its negative. Shifting the initial structure by~$s/2$ therefore makes it fixed by reflected duality. This proves the asserted pairing on every reflected fiber.

If two shifts give the pairing, their difference~$s$ changes the degrees on the two sides of~\eqref{eq:dual} by opposite amounts. Hence~$s(c)=s(a)+s(b)$ whenever~$c$ occurs in~$ab$. Every constituent of~$a^n$ then has value~$ns(a)$. Finiteness of the simple set forces~$s(a)=0$. Restricting the pairing to a ribbon fusion subcategory proves the last assertion.
\end{proof}

For~$t>0$ record the degrees of the three-point blocks in the multiplication table
\begin{equation*}
 m_{ab}^c(t)=\sum_p\dim (U_{ab}^c)^p\,t^p,\qquad
 a\star b=\sum_c m_{ab}^c(t)c,\qquad N_a(t)_{cb}=m_{ab}^c(t)\,.
\end{equation*}
Here~$(U_{ab}^c)^p$ denotes the summand of degree~$p$. Sewing makes~$\star$ associative and commutative with unit~$\one$~\cite[Proposition~3.27]{Hodge}. The unit coefficient~$\tau(a\star b)$ is~$\delta_{a,b^*}$. Reflection and cyclic permutation give
\begin{equation}\label{eq:transpose}
 m_{ab}^c=m_{b^*a^*}^{c^*},\qquad
 m_{ab}^c=m_{a^*c}^{b},\qquad N_a(t)^T=N_{a^*}(t)\,.
\end{equation}
Indeed, expanding~$\tau(a^*\star b^*\star c)$ in two orders gives~$m_{b^*a^*}^{c^*}=m_{a^*c}^b$. Thus the real matrices~$N_a(t)$ are normal. Their common positive eigenvector is obtained from~$\sum_a N_a(t)$, a strictly positive matrix by rigidity. Write~$r_a(t)$ for their Perron eigenvalues. The positive character~$r(t)$ obeys
\begin{equation}\label{eq:perron}
 r_a(t)=\|N_a(t)\|_2=r_{a^*}(t),\qquad
 r_a(t)r_b(t)=\sum_c m_{ab}^c(t)r_c(t)\,.
\end{equation}
Indeed, commutation preserves the positive Perron line and the strictly positive eigenvector identifies the spectral radius of each matrix. Normality identifies this radius with its Euclidean operator norm. On a fusion subcategory~$r$ restricts to its positive character, by uniqueness there.

\begin{lemma}[Unitarizability at one embedding]\label{lem:unit}
At the chosen embedding all categorical pure braid representations are unitarizable if and only if all~$m_{ab}^c$ are constant. If this holds on a fusion subcategory~$\K$, then for every~$a\in\K$ the entire matrix~$N_a(t)$ on~$\C$ is constant, including the columns indexed by simples outside~$\K$.
\end{lemma}
\begin{proof}
If the pure braid representations are unitarizable, the variation concentrated in type~$(0,0)$ is polarizable on every block. Frame rotations have finite scalar image~\cite[Proposition~2.17]{Hodge}, and sewing is automatically compatible with type~$(0,0)$. A choice of polarization is not part of the sewing data~\cite[Definitions~3.1 and~3.15]{Hodge}. Uniqueness and Lemma~\ref{lem:mirror} identify this grading with the normalized one. Conversely, if every~$m_{ab}^c$ is constant, nonnegativity of its coefficients forces every trivalent space to lie in degree zero. Repeated sewing puts every higher block in type~$(0,0)$ at a boundary point, hence everywhere by constancy of Hodge numbers. The polarization is definite.

For~$a$ in the subcategory, restriction of the normalization and of the positive character gives~$r_a(t)=d_a$ for all~$t>0$. Every entry of~$N_a(t)$ is bounded by this number. A finite sum of rational powers with nonnegative coefficients bounded at both zero and infinity is constant.
\end{proof}

In particular every trivalent space containing a label of~$\K$ in any position has degree zero, by~\eqref{eq:transpose} and the coefficient-of-unit rule.

\section{Integrality and parity of the degrees}\label{sec:integer}
From here through Section~\ref{sec:variance} we use a positive spherical structure, so the categorical dimensions equal the Frobenius--Perron dimensions. For a weakly integral category such a structure exists at every embedding~\cite[Propositions~8.23 and~8.24]{ENO}.

Changing the fusion tree detects twice each trivalent degree. To rule out half-integers we will compare the categorical projection onto the unit channel with orthogonal projections for positive Hodge metrics. For simples~$a,b$ put
\begin{equation*}
 H_{ab}=\Hom(\one,abb^*a^*)\cong\End(ab),
 \qquad u=\coev_{ab}\longleftrightarrow\id_{ab}\,.
\end{equation*}

\begin{lemma}[Vacuum recoupling]\label{lem:vac}
In the real recoupling interval from the tree joining~$bb^*$ to the tree splitting~$ab$ from~$b^*a^*$, the vector~$u$ starts in degree zero. Its transported value has a nonzero component in degree~$2j$ for every degree~$j$ occurring in any~$U_{ab}^c$.
\end{lemma}
\begin{proof}
Transport the frames along the interval, so the change of tree is the associativity identification. In the initial tree the two coevaluations are of degree zero. At the other endpoint decompose~$\id_{ab}$ by inclusions and dual retractions. Its summand in channel~$c$ is the inverse tensor of the pairing of Lemma~\ref{lem:mirror}, using the degree-zero two-point line. Thus the contribution of~$(U_{ab}^c)^j$ is the identity on that space, in degree~$2j$. Different channels and pairs of degrees give independent summands.
\end{proof}

For any object~$X$ write~$d_X=\FPdim(X)$. The Frobenius--Perron rank of a morphism~$g$ is
\begin{equation*}
 \rk(g)=\FPdim(\im g)=\sum_{s\in\Irr(\C)} d_s\,\operatorname{rank}\Hom(s,g)\,.
\end{equation*}
It is subadditive, cannot increase under composition and is multiplied by~$d_L$ upon tensoring with~$\id_L$.

The following estimate uses auxiliary strands to detect nontransparent summands, as in~\cite[\S 3]{Pivotal}. Here the braid image may be infinite. We obtain an orthogonal projection by taking the common kernel of the homogeneous components of the monodromy differences.

\begin{lemma}[Approximating a vacuum projection]\label{lem:probe}
Let~$\C$ be modular of rank greater than one, with the positive spherical structure. Fix a word~$Y R$ with~$Y=bb^*$ for a simple~$b$ and a tree with subtree~$Y$. Put~$P=P_{\one,Y}\otimes\id_R$, with~$P_{\one,Y}$ the projection onto the tensor unit. Put~$L=\bigoplus_{s\in\Irr(\C)}s$ and~$\ell=d_L>1$. Append~$n$ copies of~$L$ as auxiliary strands, keeping the original tree as a subtree. For each simple output and each choice of simple summands on these strands, choose a polarization of the full variation and take its positive Hodge metric at the tree. Use the orthogonal direct sum of these metrics. There is an orthogonal projection~$Q_n$ for which
\begin{equation*}
 \rk(Q_n-P\otimes\id_{L^n})
 \le d_Yd_R\ell^n(1-\ell^{-2})^n\,.
\end{equation*}
\end{lemma}
\begin{proof}
For~$1\le j\le n$ move~$Y$ to the right of~$RL^{j-1}$ by the block braiding, apply the double braiding with the~$j$th probe, and undo the move. Denote the resulting operator minus the identity by~$B_j$. All these loops are pure braids on the expanded word. They act as monodromies based at the tree, using tangential base points. Write~$P_n^0=P\otimes\id_{L^n}$. Naturality gives~$P_n^0B_j=B_jP_n^0=0$, also for the inverse loop minus the identity.

Let~$B_{j,k}$ be the component of~$B_j$ raising degree by~$k$. Griffiths transversality makes the sums of degrees in each residue class modulo~$\ZZ$ parallel~\cite[Remark~3.2]{Hodge}, so only integer jumps occur. Sewing makes~$P_n^0$ homogeneous of degree zero at this tree. Hence each~$B_{j,k}$ annihilates~$P_n^0$ on both sides.

Write~$\flat$ for the adjoint with respect to the flat, possibly indefinite polarization. Then
\begin{equation}\label{eq:sign}
 B_{j,k}^{\dagger}=(-1)^k(B_j^\flat)_{-k}\,,
\end{equation}
where~$\dagger$ denotes the positive Hodge adjoint. This follows from orthogonality of the Hodge types and the alternating signs within each residue class~\cite[Definition~3.1]{Hodge}. The operator~$B_j^\flat$ is the inverse loop minus the identity. In particular~$P_n^0 B_{j,k}^\dagger=0$.

Let~$Q_n$ be the orthogonal projection onto~$\bigcap_{j,k}\ker B_{j,k}$ in each block. These projections define an endomorphism of the word by semisimplicity. We have~$Q_nP_n^0=P_n^0$. The orthogonal complement of the intersection is spanned by the images of~$B_{j,k}^\dagger$, so~$P_n^0Q_n=P_n^0$ as well. Thus~$Q_n-P_n^0$ is idempotent and
\begin{equation*}
 \rk(Q_n-P_n^0)=\rk(Q_n)-\rk(P_n^0)
 \le \FPdim\Bigl(\bigcap_j\ker B_j\Bigr)-\rk(P_n^0)\,.
\end{equation*}
This estimate applies even if~$P_n^0$ is oblique for the chosen metrics.

To bound the excess over the unit channel, fix a nonunit simple~$S\subset Y$. The map~$A=M_{S,L}-1$ on~$SL$ is nonzero by nondegeneracy, where~$M$ denotes double braiding. Its mate~$\widehat A:S\to SLL^*$ under the tensor--Hom adjunction is monic. For a subobject~$i:C\hookrightarrow ZS$, the map~$(\id_Z\otimes A)(i\otimes\id_L)$ has rank at least~$d_C/\ell$. Indeed its mate~$(\id_Z\otimes\widehat A)i$ is monic and factors through the image of the map tensored with~$L^*$. Before the~$j$th test, move~$S$ past~$Z=RL^{j-1}$. If the surviving subobject on the preceding strands is now~$C\subset ZS$, its extension to the new strand is~$CL$. The kernel of the new test on~$CL$ has dimension at most~$(\ell-\ell^{-1})d_C$. Starting from~$SR$ and summing over the nonunit constituents of~$Y$ with multiplicity gives the bound~$(d_Y-1)d_R(\ell-\ell^{-1})^n$, which implies the estimate.
\end{proof}

\begin{theorem}[Integrality of the Hodge degrees]\label{thm:integers}
In a positive spherical braided fusion category all normalized three-point Hodge degrees of Lemma~\ref{lem:mirror} are integers.
\end{theorem}
\begin{proof}
The canonical braided embedding into the Drinfeld center is fully faithful. The center is modular and its positive spherical structure restricts to the given one~\cite[\S\S 2.9--2.10 and Corollary~3.9]{DGNO}. By Lemma~\ref{lem:mirror} we may therefore work in the center. The rank-one case follows from the vacuum axiom.

Use the three-letter word~$U=bb^*a^*$ and all simple outputs. For the output~$a^*$ we have
\begin{equation*}
 V(a^*;b,b^*,a^*)\simeq H_{ab}\simeq\End(ab)\,.
\end{equation*}
The first identification is sewing with the two-point line of degree zero. Let~$x$ be the tree fusing~$bb^*$ and~$y$ the tree fusing~$b^*a^*$. Denote by~$T$ the parallel transport along the real recoupling interval, with frames transported along the interval. In the displayed identification the initial unit-channel vector is~$u$. The projection~$P$ at~$x$ acts by
\begin{equation*}
 f\longmapsto \frac{\Tr_{\C}(f)}{d_a d_b}\id_{ab}\,.
\end{equation*}
This is the partial trace over~$b$ followed by normalization of its cup and cap. On all other output blocks~$P=0$.

Write~$T_k$ for the part of~$T$ raising degree by~$k$, and put~$F_k=(T^{-1})_{-k}T_k$. These are defined on the direct sum over all simple outputs. In the final tree the degree-$2p$ part of~$Tu$ is the sum of the projections onto the degree-$p$ spaces in~$U_{ab}^c$ over all~$c$, by the inverse pairing calculation in Lemma~\ref{lem:vac}. Since~$T$ preserves residues modulo~$\ZZ$, each occurring~$k=2p$ is an integer. The trace of a projection onto a multiplicity subspace of dimension~$m$ in channel~$c$ is~$md_c$. Since~$P$ is degree zero at~$x$, we obtain
\begin{equation}\label{eq:alpha}
 PF_kP=\alpha_k P,\qquad
 \alpha_k=\frac{\sum_c d_c\dim (U_{ab}^c)^{k/2}}{d_a d_b}>0
\end{equation}
for each such~$k$. In this formula~$T^{-1}$ is the reverse transport, so the trace uses precisely the same rigid identification at~$x$.

Now append the probes of Lemma~\ref{lem:probe} with~$R=a^*$. Perform the path inside the~$U$ subtree, keeping its exterior fixed. The gluing isomorphism of variations shows that the degree-$k$ part of this larger transport is~$T_k\otimes\id_{L^n}$ in the block decompositions, since all exterior degrees are unchanged. The corresponding assertion holds for the inverse path. Choose the same flat polarization at both ends by parallel transport on each full output block. As in~\eqref{eq:sign}, the positive adjoint of the larger degree-$k$ transport is~$(-1)^k$ times the degree-$(-k)$ part of its inverse. It follows that
\begin{equation*}
 (-1)^k Q_n(F_k\otimes\id_{L^n})Q_n
\end{equation*}
is positive semidefinite. No factorization of a polarization under sewing, and no realization of~$T_k$ by an individual braid, is required.

Put~$A_k=F_k\otimes\id_{L^n}$. Since~$P_n^0 A_k P_n^0=\alpha_k P_n^0$, subtraction gives
\begin{equation*}
 Q_n A_k Q_n-\alpha_k P_n^0
 =(Q_n-P_n^0)A_kQ_n+P_n^0 A_k(Q_n-P_n^0)\,.
\end{equation*}
By Lemma~\ref{lem:probe}, the rank of this difference is at most~$2\rk(Q_n-P_n^0)$, which is strictly less than~$\rk(P_n^0)=d_a\ell^n$ for large~$n$. Its kernel therefore meets the image of~$P_n^0$ nontrivially in at least one simple output block. On that intersection~$Q_nA_kQ_n$ acts by~$\alpha_k>0$. Positivity of~$(-1)^kQ_nA_kQ_n$ forces~$k$ to be even. Thus~$p=k/2$ is an integer.
\end{proof}

We can now specialize at both signs. Write~$A_+$ and~$A_-$ for the ordinary and signed rings over~$\ZZ$. Thus~$N_a^\pm=N_a(\pm1)$, with the plus sign referring to ordinary multiplication. They have the same unit and duality,~$N_a^-\equiv N_a^+\pmod2$ and~$|N_a^-|\le N_a^+$ entrywise. After complexification, the multiplication matrices in either ring are normal and commute, by~\eqref{eq:transpose}.

\begin{lemma}[Detection by parity]\label{lem:gap}
If every nonzero three-point space has only one parity of degrees (the parity may depend on the triple), then all three-point degrees are zero. The same conclusion follows if every entry of the signed multiplication table has absolute value equal to its ordinary entry.
\end{lemma}
\begin{proof}
At the split tree of~$H_{ab}$ the summand for~$c$ is the tensor product of~$U_{ab}^c$ and its reflected partner. By Lemma~\ref{lem:mirror} the two factors have the same parity, so all total degrees are even. Constancy of Hodge numbers gives the same conclusion throughout the variation. The connection can change degree only by one, hence the grading is parallel. Since~$u$ starts in degree zero, Lemma~\ref{lem:vac} forces~$2j=0$ for every degree~$j$ of~$U_{ab}^c$. Finally, equality of the absolute signed and ordinary multiplicities means precisely that no channel contains both parities.
\end{proof}

\section{Ordinary and signed orbit rings}\label{sec:ring}
Assume that~$\C$ is integral and that its M\"uger center~$\C'$ is either~$\Vect$ or~$\sVec$. Write~$Z$ for the group of transparent simple objects and put
\begin{equation*}
 h=|Z|\in\{1,2\}\,,\qquad D_0=D/h\,.
\end{equation*}
We call~$D_0$ the reduced dimension. The formula for the ordinary codegrees holds for both parities of~$D_0$. We require oddness for the congruence below and throughout Sections~\ref{sec:rotation} and~\ref{sec:limit}. If~$h=2$, write~$Z=\{\one,f\}$. Positivity of the ribbon structure on~$\sVec$ gives~$\theta_f=-1$,~$c_{f,f}=-\id$. For any simple~$b$, balancing gives~$\theta_{fb}=-\theta_b$. In particular~$fb\ne b$ and~$fb\ne b^*$, since~$\theta_{b^*}=\theta_b$.

The orbits therefore admit a dual-closed set~$I$ of representatives containing~$\one$. Write~$[a]$ for the orbit of~$a$ and~$[X:y]=\dim\Hom(y,X)$ for the multiplicity of a simple~$y$. Since the transparent subcategory has finite braid images, Lemma~\ref{lem:unit} implies that multiplication by~$g\in Z$ at both signs is the ordinary permutation. Define
\begin{equation*}
 B_\pm=A_\pm/(g-\one:g\in Z)\,.
\end{equation*}
Both rings are free over~$\ZZ$ with basis the orbits, because the ideal is additively generated by~$ga-a$. Their entries are sums over the output orbit. Each has the Frobenius functional~$\tau_0([a])=\delta_{[a],[\one]}$, with dual basis~$[a^*]$, by the free action. Indeed the coefficient of~$g$ in~$ab$ equals~$[b:a^*g]$, unchanged by the grading. The matrices on either orbit ring obey transpose duality. For the ordinary ring~$B_+$, the dimension character~$d$ has squared norm~$\sum_{a\in I}d_a^2=D_0$.

\begin{lemma}[Formal codegrees]\label{lem:codegrees}
For either orbit ring and each of its complex characters~$\chi$, put~$f_\chi=\sum_{a\in I}|\chi([a])|^2$. Then
\begin{equation*}
 \tau_0(w)=\sum_\chi \frac{\chi(w)}{f_\chi}\,.
\end{equation*}
The characters of~$B_+$ are indexed by~$b\in I$ and have integral formal codegrees~$f_{\chi_b}=D_0/d_b^2$. If~$D_0$ is odd, so are these codegrees. In~$B_+$ we then have, for every~$m=2^r$ with~$r\ge0$,
\begin{equation*}
 \tau_0([a]^m)\equiv\delta_{[a],[\one]}\pmod2\,.
\end{equation*}
\end{lemma}
\begin{proof}
The multiplication matrices in each complexified orbit ring are commuting normal matrices, so the ring is a product of copies of~$\CC$ and~$\chi([a^*])=\overline{\chi([a])}$. Transpose duality gives
\begin{equation*}
 e_\chi=\frac{1}{f_\chi}\sum_{a\in I}\chi([a^*])[a]\,,\qquad
 w e_\chi=\chi(w)e_\chi\,,\qquad \chi(e_\chi)=1\,.
\end{equation*}
Thus~$e_\chi$ is the primitive idempotent for~$\chi$, with unit coefficient~$1/f_\chi$. This proves the trace formula.

For the ordinary ring let~$S_{ab}$ denote the unnormalized trace of double braiding. The function~$\chi_b(a)=S_{ab}/d_b$ is a fusion character, since an encircling loop acts by this scalar on~$b$ and two such loops compose by fusion. It is trivial on~$Z$ and factors through~$B_+$. The regular element~$\sum_{x\in\Irr(\C)} d_x x$ evaluates to~$D$ at~$d$ and to zero at any other character. Furthermore~$\chi_y=d$ exactly when~$y$ is transparent. Indeed the positive trace weights and the roots of unity in the balancing formula force every eigenvalue of every double braiding with~$y$ to be one if the trace is maximal. Consequently
\begin{equation*}
 \sum_{x\in\Irr(\C)} S_{ax}S_{xb}
 =\sum_y [ab:y]\sum_x d_x S_{xy}
 =D\sum_{g\in Z}[ab:g]\,.
\end{equation*}
Rows and columns are constant on~$Z$-orbits. Writing~$S_I$ for the restriction to~$I$ gives~$S_I^2=D_0 C_I$, where~$C_I$ is the permutation matrix of duality. The columns are independent and hence yield all characters after division by~$d_b$. Since~$\overline{S_{ab}}=S_{a^*b}$, the squared norm of each column is~$D_0$, giving~$f_{\chi_b}=D_0/d_b^2$. This rational number is an algebraic integer because character values are eigenvalues of integral matrices.

Suppose now that~$D_0$ is odd. Each~$f_{\chi_b}$ divides~$D_0$ and is odd. Reducing the trace formula at a prime above two makes every weight~$1/f_{\chi_b}$ equal to one. The Frobenius map then gives~$\tau_0([a]^m)\equiv\tau_0([a])^m\pmod2$.
\end{proof}

\begin{lemma}[Transparent multiplicities]\label{lem:evenf}
Let~$a$ be simple. For~$h=2$, the multiplicity~$[a^m:f]$ is even for every positive even~$m$. For either value of~$h$, if~$D_0$ is odd and~$m=2^r\ge2$, then
\begin{equation*}
 [a^m:\one]\equiv\delta_{[a],[\one]}\pmod2\,.
\end{equation*}
\end{lemma}
\begin{proof}
Writing~$a^{m/2}=\sum_b u_b b$, the coefficient of~$f$ in the square is~$\sum_b u_b u_{fb^*}$. The involution~$b\mapsto fb^*$ has no fixed point. The assertion for the unit follows by combining this calculation with Lemma~\ref{lem:codegrees}.
\end{proof}

\section{Rotations and a positive trace pairing}\label{sec:rotation}
Assume that~$D_0$ is odd. We will compute the trace of the same rotation at two boundary configurations. One gives a fusion product and the other a positive semidefinite form. The comparison requires keeping track of the frames at the nodes.

Mark the poles~$0,\infty$ of the sphere and the~$m$th roots of unity. Use radial tangent frames at the free marks and stationary frames at the poles. For a simple output~$s$ at infinity and the unit at zero, let~$T_{m,s}(a)$ act on~$V(s;a,\dots,a)$ by the rotation through~$2\pi/m$, with the free marks and their frames rotated and the pole frames held fixed. Use the convention in which a positive full turn of a strand frame gives~$\theta_a$. Thus in a disk model the operator is the cyclic braid with the radial framing correction. For simple~$a$ the latter contributes~$\theta_a$ for one step, since the sum of the~$m$ frame rotations is one full turn. Balancing gives
\begin{equation}\label{eq:order}
 T_{m,s}(a)^m=\theta_s I\,.
\end{equation}
Indeed the full braid twist contributes~$\theta_s/\theta_a^m$, and the rotating free frames supply~$\theta_a^m$. The opposite orientation in all formulas replaces the operators by their inverses. For a direct sum~$X$ use all labeled summands and rotate the multiplicity factors as well. Equation~\eqref{eq:order} continues to hold, by the same full-twist calculation.

The rotation preserves the Hodge grading at the symmetric configuration. Indeed, after forgetting the pole frames its path projects to a constant point in the moduli space of marked curves. The endpoint identification is a holomorphic symmetry followed by a permutation of the labels. Corrections to the frames act by scalars on each simple labeling. The permutation and sewing isomorphisms respect the grading~\cite[Remark~2.27, Proposition~2.28 and Definition~3.15]{Hodge}. For a direct sum we use the direct sum grading on the labeled summands.

Equivalently, we can restrict the genus-zero modular functor of the Drinfeld center to the labels of~$\C$. As in the proof of Theorem~\ref{thm:integers}, this gives the same normalized grading. In particular we may interchange the poles, retaining the unit markings even for~$m=2$.

For~$\epsilon\in\{1,-1\}$ put~$\tr_\epsilon T= \sum_j \epsilon^j\tr(T|_{V^j})$. We also write~$\tr_+$ and~$\tr_-$ for the two choices of sign. For~$(q,m)=1$ write
\begin{equation*}
 b_{s,a}=\tr_\epsilon(T_{m,s}(a)^q),\qquad
 \nu_{m,q}^\epsilon(a)=b_{\one,a}\,.
\end{equation*}
We suppress~$m,q,\epsilon$ in~$b_{s,a}$ and extend~$\nu_{m,q}^\epsilon$ linearly in the simple basis. On a tensor product its argument will always be expanded using ordinary fusion.

\begin{lemma}[Two ways of sewing the free orbits]\label{lem:orbits}
Suppose~$m$ is even and~$(q,m)=1$. For simple~$a,b$ one has
\begin{equation}\label{eq:gram}
 \nu_{m,q}^\epsilon(ab^*)=\sum_s b_{s,a}\overline{b_{s,b}}\,.
\end{equation}
For~$n=m l$ with~$l\ge1$ and an arbitrary object~$X$, a rotation with~$l$ cycles of length~$m$ satisfies
\begin{equation}\label{eq:orbits}
 \tr_\epsilon\big(T_{n,s}(X)^{lq}\big)
   = \sum_c [X^{\otimes l}:c]\,
       \tr_\epsilon\big(T_{m,s}(c)^q\big)\,.
\end{equation}
\end{lemma}
\begin{proof}
Let~$\zeta=e^{2\pi i/m}$. Place the free orbits at~$\zeta^j z_i$ for~$0\le j<m$, where the~$z_i$ are nonzero and the~$z_i^m$ are distinct. For a direct sum, any labeling that is nonconstant on a cycle is carried to a different summand and contributes zero trace in every degree. We may therefore fix a constant label on each orbit. Rotating a path of such configurations by~$q$ steps shows that the rotation operator intertwines parallel transport. It also preserves each Hodge summand fiberwise. Its eigenvalues lie in a fixed finite set by~\eqref{eq:order}. Continuity of the Hodge summands therefore makes the trace on each summand constant, even when the grading varies under transport.

To take a nodal limit, pass to roots of the smoothing parameters that kill the finite boundary monodromies, as in Lemma~\ref{lem:cover}. The flat operator extends in these coordinates, and the Hodge subbundles extend by the sewing axioms on the compactified moduli stack~\cite[Definition~3.15]{Hodge}. Along a fixed ray in a smoothing parameter~$u$, we may multiply the lengths of tangent vectors on a shrinking component by~$|u|$. This gives finite nonzero limits in the rescaled coordinate. Positive rescalings form a contractible space and conjugate the transport at the base point, leaving the traces unchanged.

\smallskip\noindent\emph{Colliding rays.}
Let~$z_i=1+u c_i$ with distinct constants~$c_i$, and let~$u$ tend to zero along a ray. In the chart of the~$j$th tail the coordinate~$w=(\zeta^{-j}z-1)/u$ is carried identically to the corresponding coordinate on tail~$j+q$. At time~$v$ use the frame direction~$e^{2\pi i qv/m}\zeta^j$. The product of the node coordinates~$\zeta^{-j}z-1$ and~$1/w$ is~$u$, unchanged in the moving frame. Thus the root of~$u$ stays fixed, there is no internal rotation of the tails and the central component has radial frames at the new marks.

Only constant tuples of intermediate labels~$c$ contribute to the trace, since there is one cycle on the tails. On the~$m$ copies of the same tail space the cyclic interchange has weighted trace~$\sum_j\epsilon^{mj}\dim V(c;X,\ldots,X)^j$. There is no Koszul sign in the permutation of these ordinary vector spaces. Since~$m$ is even this is the ordinary multiplicity. The central trace now gives~\eqref{eq:orbits}. The regular~$n$-gon and the configuration used in the limit lie in the same connected family, since one can move the orbit representatives successively in~$\CC^*$ avoiding finitely many forbidden points. When~$l=1$, the formula is additivity on a single orbit, with one multiplicity basis vector repeated around the cycle.

For two free orbits labeled by~$a$ and~$b^*$ with output~$\one$, the same collision has tail multiplicities~$[ab^*:c]$. Its trace is therefore~$\nu_{m,q}^{\epsilon}(ab^*)$.

\smallskip\noindent\emph{Separating the two circles.}
Use radii~$u,1$ for~$a,b^*$ respectively. As~$u\to0$, use the inner coordinate~$z/u$ and the outer coordinate~$z$, with node coordinates~$u/z$ and~$z$ whose product is~$u$. The seam frames remain stationary on both branches. The inner rotation has output~$s$. In the coordinate~$1/z$ the exterior becomes a disk with output~$s^*$ and the opposite angular direction. Moving the label to the output introduces no degree shift because the two-point line has degree zero. The frame corrections at the node are inverse throughout the isotopy. They preserve the smoothing parameter and introduce no residual Dehn twist. Equivalently, interpolate the angular motion to zero in the separating annulus and back to the same angle on the other side. The difference from uniform rotation has a real angular lift vanishing on both boundaries of that annulus, so it is isotopic to the identity relative to those boundaries. Inverting the exterior coordinate changes a radial frame to its negative, a constant change of frame on every free strand, which conjugates the operator. The sewing action in channel~$s$ is therefore
\begin{equation*}
 T_{m,s}(a)^q\otimes T_{m,s^*}(b^*)^{-q}\,.
\end{equation*}
By Lemma~\ref{lem:mirror}, the reflected pairing identifies equal degrees on the two blocks with labels~$b$ and~$b^*$ and respective outputs~$s$ and~$s^*$. Reflection reverses the angular motion. Replacing~$-\bar z$ by~$\bar z$ adds a half-turn, which reindexes the equal marks since~$m$ is even. Thus~$T_{m,s^*}(b^*)^{-q}$ is inverse transpose to~$T_{m,s}(b)^q$ on the paired spaces. Its weighted trace is~$\overline{b_{s,b}}$, since the eigenvalues are roots of unity and the weights are real. Summing over~$s$ proves~\eqref{eq:gram}.
\end{proof}

\begin{proposition}[Rigidity of the rotation pairing]\label{prop:rigid}
For~$m=2^r\ge2$,~$q$ odd, and~$\epsilon=\pm1$,
\begin{equation}\label{eq:delta}
 \nu_{m,q}^\epsilon(a)=\delta_{[a],[\one]}\,.
\end{equation}
Moreover, if~$h=2$, then~$\tr_\epsilon(T_{m,f}(a)^q)=0$ for every simple~$a$.
\end{proposition}
\begin{proof}
Abbreviate the functional by~$\nu$. The matrix~$G_{ab}=\nu(ab^*)$ is positive semidefinite by~\eqref{eq:gram}. The entries of~$G$ belong to~$\ZZ[\zeta_m]$, since the output of~$\nu$ is the unit. Every field conjugate of~$G$ is positive semidefinite as well. Indeed each conjugation on these roots of unity replaces~$q$ by another odd exponent, and the signs are rational. This assertion concerns conjugates of a trace on a fixed grading. It uses no comparison of Hodge decompositions at different embeddings of the category.

We have~$\nu(\one)=1$. For~$h=2$, the degrees on~$\sVec$ vanish and the radial rotation of~$m$ copies of~$f$ acts by~$\theta_f(-1)^{m-1}=1$. Hence~$\nu(f)=1$. The vector~$e_{\one}-e_f$ has squared norm zero for~$G$. Positive semidefiniteness places this vector in the kernel, so~$\nu(fa)=\nu(a)$ for every~$a$. Thus~$\nu$ descends to~$B_+$.

Reduce at a prime above two. The~$m$th roots of unity and both signs reduce to one. By Lemma~\ref{lem:evenf},
\begin{equation*}
 \nu(a)\equiv[a^m:\one]\equiv\tau_0([a])\,.
\end{equation*}
Consequently the submatrix of~$G$ indexed by~$I$ reduces to the identity. Its determinant is nonzero, so this submatrix and all its conjugates are positive definite.

Define~$z=\sum_{a\in I}\nu(a)[a^*]$ in the complexified ordinary orbit ring. We have~$\tau_0(zw)=\nu(w)$. The matrix of multiplication by~$z$ in the orbit basis is the transpose of the restricted Gram matrix. Its eigenvalues~$\lambda_\chi=\chi(z)$ are algebraic integers, and all their conjugates are positive. Also
\begin{equation*}
 1=\tau_0(z)=\sum_\chi\frac{\lambda_\chi}{f_\chi},
 \qquad \sum_\chi\frac1{f_\chi}=1\,.
\end{equation*}
Average the first equality over a common Galois field. Each weight is rational. The arithmetic mean of the conjugates of each~$\lambda_\chi$ is at least one, since its norm is a positive integer. Equality of the two sums forces equality for every character, so every~$\lambda_\chi=1$. This proves~$z=[\one]$ and~\eqref{eq:delta}.

For~$h=2$ we also have, for every simple~$a$,
\begin{equation*}
 \sum_s |b_{s,a}|^2=\nu(aa^*)=[aa^*:\one]+[aa^*:f]=1\,,
\end{equation*}
since~$fa\ne a$. Thus~$|b_{f,a}|\le1$. The eigenvalues of the one-step~$f$-output operator are~$2m$th roots of unity, by~\eqref{eq:order}. Every conjugate of~$b_{f,a}$ is obtained by another odd power and hence also has absolute value at most one. Yet~$b_{f,a}$ reduces to~$[a^m:f]\equiv0$ in residue characteristic two. If nonzero, its absolute norm would be a positive integer divisible by two and at most one. This proves the vanishing.
\end{proof}

\section{The dyadic congruence and its limit}\label{sec:limit}
Keep the hypothesis that~$D_0$ is odd. The trace computation for rotations of smaller polygons determines the trace of every nonidentity power on a polygon with~$2^k$ vertices.

\begin{proposition}\label{prop:congruence}
For any object~$X$, let~$x$ be its image in the common orbit basis. Then for~$n=2^k$ with~$k\ge1$,
\begin{equation}\label{eq:congr}
 \tau_0(x^{\star_- n})\equiv\tau_0(x^{\star_+ n})\pmod{2n}\,.
\end{equation}
\end{proposition}
\begin{proof}
For~$s\in Z$ consider the whole block~$V(s;X,\ldots,X)$ with~$n$ inputs. For~$1\le j<n$, write~$l=\gcd(j,n)$,~$m=n/l$,~$q=j/l$. Thus~$m\ge2$ is a power of two and~$q$ is odd. By~\eqref{eq:orbits} and Proposition~\ref{prop:rigid}, the signed and ordinary traces of~$T_{n,s}(X)^j$ agree. For~$s=\one$ both are the sum of the ordinary multiplicities of the transparent labels in~$X^{\otimes l}$. For~$s=f$ both vanish.

Choose~$\xi$ with~$\xi^n=\theta_s^{-1}$. By~\eqref{eq:order} the operator~$\xi T_{n,s}(X)$ defines an action of the cyclic group of order~$n$. Put~$T=T_{n,s}(X)$. On the sum of the odd-degree spaces we have
\begin{equation*}
 \tr\bigl((\xi T)^j|_{V^{\mathrm{odd}}}\bigr)
 =\frac{\xi^j}{2}\bigl(\tr_+(T^j)-\tr_-(T^j)\bigr)=0
 \qquad (1\le j<n)\,.
\end{equation*}
Averaging over the group gives~$\dim V^{\mathrm{odd}}=n\dim (V^{\mathrm{odd}})^{\langle\xi T\rangle}$. Hence the ordinary dimension minus the signed dimension is a multiple of~$2n$. Sewing computes these dimensions as the coefficients of~$s$ in the two powers in~$A_\pm$. Summing over~$s\in Z$ proves~\eqref{eq:congr}.
\end{proof}

\begin{theorem}[Vanishing at one embedding]\label{thm:local}
Suppose~$\C$ is integral,~$\C'$ is~$\Vect$ or~$\sVec$, and~$D_0=D/\FPdim(\C')$ is odd. Then all normalized three-point degrees vanish. In particular, all pure braid representations arising from~$\C$ are unitarizable at the chosen embedding.
\end{theorem}
\begin{proof}
Let~$X=\bigoplus_{a\in I}d_a a$ and~$x=\sum_{a\in I}d_a[a]$. Integrality makes~$X$ an object of~$\C$. In~$B_+$, multiplication by~$x$ has matrix~$dd^T$ by rigidity, where~$d=(d_a)_{a\in I}$. Since~$d^Td=D_0$, we have~$\tau_0(x^{\star_+ n})=D_0^{n-1}$. Let~$H=L^-_x$ be the matrix of multiplication by~$x$ in~$B_-$, with index~$0$ for the unit orbit. The entrywise parity of the two tables and Proposition~\ref{prop:congruence} give, respectively,
\begin{equation}\label{eq:matrix}
 H\equiv dd^T\pmod2,\qquad
 (H^{2^k})_{00}\equiv D_0^{2^k-1}\pmod{2^{k+1}}\,.
\end{equation}
The first congruence singles out one eigenvalue that is a unit at the chosen prime. The second determines the weight of its idempotent in characteristic zero.

Work in a splitting field for~$B_-$ and complete at a prime over two. With~$b=|I|$, the characteristic polynomial of~$H$ reduces to~$T^{b-1}(T-1)$ since~$D_0$ is odd. All eigenvalues are integral. Exactly one reduces to one and it is simple. Its~$2^k$-th powers tend to one, since for~$u\equiv1$ modulo the maximal ideal the valuation satisfies
\begin{equation*}
 v(u^2-1)\ge v(u-1)+\min\{v(2),v(u-1)\}\,.
\end{equation*}
The other eigenvalues reduce to zero, so their powers tend to zero.

The primitive idempotents are defined over the splitting field before completion. Simultaneous diagonalization shows that~$H^{2^k}$ converges to multiplication by a single primitive idempotent~$e_\psi$. Taking the limit in the second congruence of~\eqref{eq:matrix} yields
\begin{equation*}
 \tau_0(e_\psi)=1/D_0\,,
\end{equation*}
since~$D_0^{2^k}\to1$. This equality holds in the number field by injectivity into its completion. Applying the idempotent formula of Lemma~\ref{lem:codegrees} to the signed ring over~$\CC$ gives
\begin{equation}\label{eq:norm}
 \sum_{a\in I}|\psi([a])|^2=D_0=\sum_{a\in I}d_a^2\,.
\end{equation}
Thus the single signed character selected by the limit has the same squared norm as the ordinary dimension character.

For every simple~$a$, the signed orbit matrix is entrywise bounded in absolute value by its ordinary counterpart. Hence~$|\psi([a])|\le d_a$ by spectral radius comparison. Equation~\eqref{eq:norm} forces equality for every~$a$. Pull the character back to~$A_-$ and write~$\psi(a)=\psi([a])$. In the original simple basis
\begin{equation*}
 d_a d_b=|\psi(a)\psi(b)|
 \le\sum_c|m_{ab}^c(-1)|d_c
 \le\sum_c m_{ab}^c(1)d_c=d_a d_b\,.
\end{equation*}
As~$d_c>0$, equality holds on each channel. Apply Lemmas~\ref{lem:gap} and~\ref{lem:unit}.
\end{proof}

\section{From unitarizability to property F}\label{sec:end}
We return to an arbitrary weakly integral braided fusion category. Two facts about dimension will be used repeatedly. In a faithful grading, the neutral component has dimension~$D$ divided by the order of the grading group~\cite[Proposition~2.21]{DGNO}. For a fusion subcategory~$\K\subset\C$, the dimension~$\FPdim(\K)$ is integral~\cite[Corollary~2.20]{DGNO} and the ratio~$D/\FPdim(\K)$ is an algebraic integer~\cite[Proposition~8.15]{ENO}. Thus~$\FPdim(\K)$ divides~$D$.

\begin{proof}[Proof of Theorem~\ref{thm:dyadic}]
First suppose~$\C'$ is~$\Vect$ or~$\sVec$. The dimension grading of Gelaki and Nikshych~\cite[Theorem~3.10]{GN} is a faithful grading by an elementary abelian~$2$-group. Its neutral component consists of the objects of integral dimension. In particular, odd~$D$ forces integrality. If~$\C$ is slightly degenerate, the neutral component contains~$\sVec$, so its dimension is even. As~$4\nmid D$, the grading must again be trivial.

Thus in the nondegenerate case with~$D$ odd and the slightly degenerate case with~$D/2$ odd, we may apply Theorem~\ref{thm:local}. Take a number field of definition as in Appendix~\ref{sec:arith}. At every complex embedding the fusion rules are the same, and the equations defining transparency are preserved. The self-braiding of the transparent fermion is still~$-1$. With the positive spherical structure at each embedding, Theorem~\ref{thm:local} gives unitarizability everywhere at infinity. Corollary~\ref{cor:infinity} then gives finite images.

When~$\C$ is nondegenerate and~$D$ is twice an odd integer, the splitting theorem of Chakravarthy, Czenky and Plavnik~\cite[Corollary~3.9]{CCP} gives a Deligne product of a pointed semion category and an odd-dimensional modular category. The pure images of the pointed factor are finite because the simple multiplicity spaces have dimension at most one and the monodromy scalars have finite order. On simple external products the pure representations are tensor products, so the preceding case applies to the other factor.

For a general center we use Deligne's classification~\cite[Theorem~2.43]{DGNO}. It gives~$\C'\simeq\Rep(H,z)$ for a finite group~$H$ and a central element~$z$ with~$z^2=1$. Its even part is~$\E=\Rep(G)$ for~$G=H/\langle z\rangle$. Since~$\E$ is central, de-equivariantization gives a faithful dominant braided functor~$F\colon\C\to\B=\C_G$ and a braided action with~$\C\simeq\B^G$. The dimension and centralizer formulas~\cite[Propositions~4.22, 4.26 and~4.30(iii)]{DGNO} give
\begin{equation*}
 \FPdim(\B)=D/|G|\,,\qquad
 \B'\simeq(\C')_G\simeq
 \begin{cases}
   \Vect & \text{if } z=1\,,\\
   \sVec & \text{if } z\ne1\,.
 \end{cases}
\end{equation*}
Indeed, de-equivariantizing~$\Rep(H,z)$ by its even part leaves representations of~$\langle z\rangle$ with parity given by~$z$. The integer~$D/|G|$ is still not divisible by four. The cases just proved give property~F for~$\B$. Faithfulness of~$F$ identifies the braid image on each~$X^{\otimes n}$ with the image on~$F(X)^{\otimes n}$.
\end{proof}

\subsection{The adjoint subcategory}
The adjoint subcategory~$\C_{\ad}$ is generated by the objects~$aa^*$ with~$a$ simple. It lies in the neutral component of the dimension grading because the degrees of~$a$ and~$a^*$ are inverse. For any weakly integral~$\C$ we claim that
\begin{equation}\label{eq:adtransfer}
 \PF(\C_{\ad})\ \Longrightarrow\ \PF(\C)\,.
\end{equation}
Assume~$\PF(\C_{\ad})$. Applying a field embedding to the matrices preserves finiteness, so averaging gives unitarizability at each embedding. By Lemma~\ref{lem:unit},~$N_c(t)$ is constant on~$\C$ for~$c\in\C_{\ad}$. If~$c$ occurs in~$aa^*$, then~$c\in\C_{\ad}$ and~$m_{aa^*}^c(t)=m_{ca}^a(t)$ by~\eqref{eq:transpose} and commutativity. Hence~\eqref{eq:perron} gives
\begin{equation*}
 r_a(t)^2=\sum_{c\subset aa^*}m_{aa^*}^c(t)r_c(t)
 =\sum_{c\subset aa^*}m_{aa^*}^c(1)d_c=d_a^2\,,
\end{equation*}
where the sum runs over distinct simple constituents. Every entry of~$N_a(t)$ is bounded by~$r_a(t)=d_a$ for all~$t>0$, so it is constant. Lemma~\ref{lem:unit} and Corollary~\ref{cor:infinity} prove~\eqref{eq:adtransfer}.

\begin{corollary}[The adjoint subcategory]\label{cor:adjoint}
Let~$\C$ be any weakly integral braided fusion category. If~$4\nmid\FPdim(\C_{\ad})$, then~$\PF(\C)$ holds. This includes strictly weakly integral categories of dimension four times an odd integer.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:dyadic} applies to~$\C_{\ad}$, so~\eqref{eq:adtransfer} gives the first assertion. If~$\C$ is weakly integral but not integral, the dimension grading is nontrivial. Its neutral component has dimension dividing~$D/2$, and~$\FPdim(\C_{\ad})$ divides that dimension. For~$D=4u$ with~$u$ odd, this excludes divisibility by four.
\end{proof}

\subsection{Odd simple dimensions}
When~$D_0$ is even, a different use of reduction modulo two produces a grading, provided the simple dimensions are odd.

\begin{lemma}\label{lem:sign}
Suppose~$\C'$ is~$\Vect$ or~$\sVec$, every simple dimension is an odd integer, and~$D_0=D/\FPdim(\C')$ is even. Then~$\C$ admits a faithful grading by~$\ZZ/2\ZZ$.
\end{lemma}
\begin{proof}
Use the ordinary orbit ring and the characters of Lemma~\ref{lem:codegrees}. Fix a prime above two in a splitting field. There is some orbit~$[y]\ne[\one]$ for which~$\chi_y\equiv d$ at this prime. Otherwise for each other character~$\chi$ one could choose a basis element~$a_\chi$ separating it from~$d$ in the residue field. The product
\begin{equation*}
 \prod_{\chi\ne d}
 \frac{a_\chi-\chi(a_\chi)[\one]}{d(a_\chi)-\chi(a_\chi)}
\end{equation*}
evaluates to one at~$d$ and to zero at every other character. It would therefore express the primitive idempotent for~$d$ with coefficients integral at the chosen prime. This contradicts its unit coefficient~$1/D_0$.

Since every~$d_a$ is odd, the congruence~$\chi_y\equiv d$ implies~$\chi_y([a])\ne0$ for every~$a$. Symmetry of~$S$ gives~$\chi_a([y])\ne0$ as well. Average
\begin{equation*}
 1=\tau_0([y][y^*])=\sum_{a\in I}\frac{|\chi_a([y])|^2}{f_{\chi_a}}
\end{equation*}
over a common Galois field. The conjugate of~$\chi_a([y])\chi_a([y^*])$ is the same product for a conjugate character, hence positive. The norm argument of Proposition~\ref{prop:rigid} shows that every squared modulus is one. In particular~$d_y=1$.

Since~$y$ is invertible, the double braiding of~$y$ with~$a$ is the scalar~$\chi_y([a])/d_a$. These roots of unity reduce to one. Their orders are powers of two because reduction is injective on roots of odd order. The hexagon gives multiplicativity on every fusion channel, so the scalars define a tensor automorphism of the identity. It is nontrivial because~$y$ is not transparent. Raising it to half its order gives an automorphism of order two, whose signs define the desired grading.
\end{proof}

\begin{corollary}[Slightly degenerate categories]\label{cor:oneextra}
A slightly degenerate weakly integral category of dimension~$4u$, with~$u$ odd, has property~F.
\end{corollary}
\begin{proof}
Corollary~\ref{cor:adjoint} covers the nonintegral case. In the integral case, Lemma~\ref{lem:codegrees} gives~$d_b^2\mid D_0=2u$, so every~$d_b$ is odd. The neutral component of the grading in Lemma~\ref{lem:sign} has dimension~$2u$ and contains~$\C_{\ad}$. Thus~$\FPdim(\C_{\ad})$ divides~$2u$, and Corollary~\ref{cor:adjoint} applies again.
\end{proof}

\begin{theorem}[Odd dimensions of simple objects]\label{thm:oddlabels}
Let~$\C$ be a weakly integral braided fusion category. If each simple object of~$\C_{\ad}$ has odd integral dimension, then~$\C$ has property~F. This holds in particular if every~$d_a^2$ is odd.
\end{theorem}
\begin{proof}
By~\eqref{eq:adtransfer} it suffices to prove property~F for integral braided fusion categories in which all simple dimensions are odd. We induct on~$D$, starting with~$\Vect$.

If the even Tannakian part~$\Rep(G)$ of the center is nontrivial, use the central de-equivariantization~$F\colon\C\to\B$ from the proof of Theorem~\ref{thm:dyadic}. Every simple~$Y$ of~$\B$ occurs in some~$F(X)$ with~$X$ simple. The isotypic summands of~$F(X)$ in any one~$G$-orbit form an equivariant subobject. Simplicity of~$X$ therefore leaves a single orbit, and equivariance makes the multiplicities equal. Since tensor functors preserve Frobenius--Perron dimensions,~$d_X$ is a positive integral multiple of~$d_Y$. Thus~$d_Y$ is a rational algebraic integer and divides the odd integer~$d_X$. The induction hypothesis applies to~$\B$, and faithfulness gives the result for~$\C$.

We are left with~$\C'=\Vect$ or~$\sVec$. If~$D_0$ is odd, apply Theorem~\ref{thm:local} at every embedding and then Corollary~\ref{cor:infinity}. If~$D_0$ is even, the neutral component of the grading in Lemma~\ref{lem:sign} has smaller dimension and still has odd simple dimensions. By induction it has property~F. Its subcategory~$\C_{\ad}$ inherits property~F, and~\eqref{eq:adtransfer} finishes the proof. The last assertion follows because the simple dimensions in~$\C_{\ad}$ are integers.
\end{proof}

\begin{corollary}[Even-dimensional center]\label{cor:evencenter}
If~$D=4u$ for~$u$ odd and~$\FPdim(\C')$ is even, then~$\C$ has property~F.
\end{corollary}
\begin{proof}
Use the same central de-equivariantization by~$\Rep(G)$. If~$|G|$ is even, the quotient dimension is not divisible by four. Otherwise the quotient has center~$\sVec$ and dimension four times an odd integer. Use Theorem~\ref{thm:dyadic} or Corollary~\ref{cor:oneextra}, respectively, and faithfulness.
\end{proof}

\section{Two criteria in even dimension}\label{sec:variance}
The limit in Section~\ref{sec:limit} depends on odd reduced dimension. When~$D_0$ is even,~$(dd^T)^2$ vanishes modulo two in the orbit basis. Every eigenvalue of the signed regular matrix then reduces to zero, and the limit of its dyadic powers is the zero matrix. It gives no individual idempotent weight. Odd codegrees were also needed to prove nonsingularity of the rotation pairing.

We give two criteria for the vanishing of the normalized degrees that do not use the rotation identities. In this section~$\C$ is any integral braided fusion category at a fixed embedding. We work in the original simple basis, with full dimension~$D$, dimension vector~$d$ and regular object~$R=\bigoplus_a d_a a$.

\begin{proposition}[Positivity of the signed regular matrix]\label{prop:positive}
All normalized degrees vanish if and only if the real symmetric matrix~$H=L^-_R$ is positive semidefinite.
\end{proposition}
\begin{proof}
If all degrees vanish,~$H=dd^T$. Conversely, let~$H$ be positive semidefinite. The bound~$|H|\le dd^T$ puts its spectrum in~$[0,D]$, so~$A=DH-H^2$ is also positive semidefinite. For the unit vector~$e_0$ we have~$He_0=d$ and~$H_{00}=1$, so~$e_0^T A e_0=D-d^Td=0$. Hence~$Ae_0=0$, or equivalently~$Hd=Dd$. Since~$(dd^T-H)d=0$ and~$d$ is strictly positive, the nonnegative matrix~$dd^T-H$ vanishes. This matrix is the sum of~$d_a(N_a^+-N_a^-)$ over all simples~$a$. Each summand is entrywise nonnegative, so the two multiplication tables agree. Lemma~\ref{lem:gap} now applies.
\end{proof}

\begin{proposition}[A variance criterion at one prime]\label{prop:variance}
Let~$L=\max_{a,b}\sum_c[ab:c]^2$. Choose an odd prime~$p>\max\{D,D^4(L-1)^2\}$. Set
\begin{equation*}
 h_j=\dim V(\one;\underbrace{R,\ldots,R}_{p})^j,\qquad
 M_i=\sum_j j^i h_j\quad (0\le i\le2)\,,
\end{equation*}
where~$M_0=\sum_j h_j$. Then the normalized degrees vanish if and only if
\begin{equation}\label{eq:variance}
 M_0 M_2-M_1^2\equiv0\pmod p\,.
\end{equation}
\end{proposition}
\begin{proof}
Choose a trivalent tree with~$n\ge3$ external legs labeled by~$R$. A homogeneous basis of the vacuum block is obtained by choosing a simple summand on each external leg, a simple label on each internal edge and a homogeneous basis vector at every vertex. Choose one such basis element uniformly, counting all multiplicities. At a vertex with three outgoing labels~$a,b,c$ and degree~$j$ the joint probability is
\begin{equation*}
 \frac{d_a d_b d_c}{D^2} [t^j]m_{ab}^{c^*}(t)\,.
\end{equation*}
This is a probability law by the dimension character. Cyclic symmetry and the mirror pairing allow any orientation, with the two labels along an internal edge dual. The marginal of a label is~$d_a^2/D$ and any two incident labels are independent, by summing over the third.

To verify that this law gives the correct joint distribution on the tree, choose any root vertex and sample it with the displayed probabilities. At the other vertices sample conditionally on the incoming label, independently along the branches. The product of the vertex probabilities divided by the internal edge marginals is~$D^{1-n}$ times the product of the external dimensions and the graded multiplicities. This agrees with the uniform distribution by sewing, since~$\dim V(\one;R,\ldots,R)=D^{n-1}$.

Write~$J$ for the degree at one vertex,~$v=\operatorname{Var}(J)$ and~$w=\operatorname{Var}(\mathbb E[J\mid a])$ for one incident label. Adjacent vertex degrees have covariance~$w$ by conditional independence and equality of the conditional means for dual labels. Nonadjacent degrees are independent since at an intervening vertex the two path labels are independent and the two outgoing subtrees are sampled conditionally on these labels. As the tree has~$n-2$ internal vertices and~$n-3$ internal edges, the total degree~$J_{\mathrm{tot}}$ satisfies
\begin{equation}\label{eq:treevar}
 \operatorname{Var}(J_{\mathrm{tot}})=(n-2)v+2(n-3)w\,.
\end{equation}

The vertex law gives~$D^4v\in\ZZ$. We also have~$D^4w\in\ZZ$. In fact,
\begin{equation*}
 \mathbb E[J\mid a]=\frac{1}{D d_a}\sum_{b,c,j} d_b d_c\, j\,[t^j]m_{ab}^{c^*}(t)\,.
\end{equation*}
On squaring, the factor~$d_a^2$ in the denominator cancels against the marginal~$d_a^2/D$. At~$n=p$, Fermat's theorem gives~$M_0=D^{p-1}\equiv1\pmod p$. Since~$p$ is prime to all denominators,~\eqref{eq:treevar} yields
\begin{equation*}
 M_0M_2-M_1^2=M_0^2\operatorname{Var}(J_{\mathrm{tot}})
 \equiv -2v-6w\pmod p\,.
\end{equation*}

Let~$m$ be the largest absolute trivalent degree. Lemma~\ref{lem:vac} connects zero to a component of absolute degree~$2m$ on some~$H_{ab}$. If any intermediate integer degree were absent, Griffiths transversality would split the variation into parallel parts on either side of that gap. Counting the intervening degrees gives~$2m+1\le\dim H_{ab}\le L$.

The three centered conditional means at a vertex are the orthogonal projections of~$J-\mathbb E J$ onto the spaces of centered functions of the individual labels. Pairwise independence makes these three spaces mutually orthogonal. Thus~$3w\le v\le m^2$, and the integer~$D^4(2v+6w)$ satisfies
\begin{equation*}
 0\le D^4(2v+6w)\le 4D^4m^2\le D^4(L-1)^2<p\,.
\end{equation*}
The congruence forces~$v=0$. Every trivalent degree occurs with positive probability and zero occurs at the unit. Hence all degrees are zero. The converse is immediate.
\end{proof}

\begin{remark}[A spectral expression for the variance]
Put~$t=e^s$,~$r=(r_a(e^s))_a$,~$f(s)=r^Tr$ and~$\lambda(s)=d^Tr$. The Perron line depends analytically on~$s$ near zero by simplicity for~$\sum_a N_a(t)$, with~$r_{\one}=1$. Regard~$E=r/f$ as an element of the deformed algebra. By~\eqref{eq:transpose} and~\eqref{eq:perron},~$a\star E=r_a E$, so~$E$ is idempotent. Since~$R-\lambda E$ vanishes at zero and annihilates~$E$, we have
\begin{equation*}
 \tau(R^{\star n})=\lambda(s)^n/f(s)+O(s^n)\,.
\end{equation*}
For~$n\ge3$ the second logarithmic derivative at zero is the variance computed above. Comparing the slope and constant term in~$n$ gives~$(\log\lambda)''(0)=v+2w$ and~$(\log f)''(0)=2v+6w$. Thus the obstruction in~\eqref{eq:variance} is exactly the negative of the latter derivative modulo~$p$.
\end{remark}

Neither the positivity in Proposition~\ref{prop:positive} nor the congruence in Proposition~\ref{prop:variance} has been established here in general. A vanishing statement only for ungraded cyclic traces would not supply the required second moment.

\subsection{Examples and the parity hypothesis}
\paragraph{A Drinfeld double.}
Let~$G=C_7\rtimes C_3$, where a generator of~$C_3$ acts by multiplication by two. The representations of the untwisted Drinfeld double of~$G$ can be realized as conjugation-equivariant bundles over~$G$ with convolution. A simple label consists of a conjugacy class and an irreducible character of the centralizer of a representative. Write~$\chi_a(g,h)$ for the trace of~$h$ on the fiber of~$a$ at~$g$ when~$gh=hg$. This category has~$25$ simple labels, dimension~$441$ and maximal fusion coefficient three.

Use the trivial grading and the braiding~$c(v_g\otimes w)=g\cdot w\otimes v_g$. The one-step rotation moves the first strand, of flux~$g$, to the back. Its radial twist acts on its own fiber by~$g$. Insert~$h\in C_G(k)$, where~$k$ represents the output class, and put~$z=hg$. The action on a tensor is then a cyclic left shift with~$z$ acting on every factor. A fixed flux tuple must satisfy
\begin{equation*}
 g_i=z^{1-i}g z^{i-1}\quad(1\le i\le m)\,,\qquad
 z^m\in C_G(g)\,,\qquad
 g_1\cdots g_m=(gz^{-1})^m z^m=h^{-m}z^m=k\,.
\end{equation*}
The trace around this cycle is~$\chi_a(g,z^m)$. Projecting to the output character gives, for~$q=1$,
\begin{equation*}
 b_{s,a}=\frac{1}{|C_G(k)|}
 \sum_{h\in C_G(k)}\overline{\chi_s(k,h)}
 \sum_{\substack{g\in G,\ z=hg\\ z^m\in C_G(g),\ h^{-m}z^m=k}}\chi_a(g,z^m)\,.
\end{equation*}

The accompanying script \texttt{anc/verify\_dyadic.py} evaluates this formula and the fusion multiplicities independently in~$\ZZ[\zeta_{21}]$. For each~$m=2,4,8,16,32,64$ it verifies all~$625$ entries of~\eqref{eq:gram} and the corresponding~$2500$ entries for the dimension-$882$ category obtained by taking the Deligne product with~$\sVec$. It also checks the regular projector through modulus~$2^{101}$.

\paragraph{Two graded rings.}
For a formal test of~\eqref{eq:treevar}, adjoin a basis element~$x$ to the group ring of~$C_3$ and set
\begin{equation*}
 gx=xg=x\quad(g\in C_3)\,,\qquad
 x^2=\sum_{g\in C_3}g+P(t)x\,.
\end{equation*}
For~$P(t)=t+t^{-1}$ and~$P(t)=1+t$, evaluation at~$t=1$ gives~$d_x=3$,~$D=12$ and~$L=7$. The two pairs~$(v,w)$ are~$(3/8,0)$ and~$(39/256,3/256)$, respectively. The script computes the first three moments by multiplication for~$3\le n\le16$, and at~$p=1\,000\,003$ it gives the residues~$250\,000$ and~$125\,000$ for~$M_0M_2-M_1^2$. These are tests of the moment identities in formal rings. No categorical realization of the gradings is assumed.

\paragraph{Failure of nonsingularity.}

The even-dimensional obstruction is visible already for the pointed modular category on~$C_2\times C_2$ with trivial associator and braiding~$c_{(a,b),(c,d)}=(-1)^{ad}$. All second radial vacuum indicators are one, since the twist~$(-1)^{ab}$ cancels the self-braiding. Thus the Gram matrix at~$m=2$ is the all-ones matrix of rank one, although every braid image is finite. The reduction to the identity in Proposition~\ref{prop:rigid} can therefore fail in even reduced dimension.

\appendix

\section{Boundedness at finite places}\label{sec:arith}
In the appendices~$\C$ may be any complex braided fusion category. The proof of the following theorem is independent of the Hodge grading and of weak integrality. By~\cite[Corollary~7.13]{Hodge}, the fusion and braiding data admit a common number field of definition~$K$. Enlarge~$K$ to fix split models of the simple objects and bases of the fusion spaces. We use direct sums of these models for arbitrary inputs and outputs. Write~$V_K(W;X_1,\ldots,X_n)$ for the resulting~$K$-form of~$V(W;X_1,\ldots,X_n)$, and~$\rho_W(X_1,\ldots,X_n)$ for the action of the pure braid group~$P_n$ on this space.

\begin{theorem}[Finite places]\label{thm:places}
For every tuple of objects, every output~$W$ and every finite place~$v$ of~$K$, the image of~$\rho_W(X_1,\ldots,X_n)$ is relatively compact in
\begin{equation*}
 \GL\bigl(V_K(W;X_1,\ldots,X_n)\otimes_K K_v\bigr)\,.
\end{equation*}
Every eigenvalue of every colored pure braid is an algebraic unit. Both conclusions also hold for the ordinary braid group on tensor powers.
\end{theorem}

\begin{corollary}[Finiteness criterion]\label{cor:infinity}
A fixed representation as in Theorem~\ref{thm:places} has finite image if and only if it is unitarizable at every complex embedding of its field of definition.
\end{corollary}
\begin{proof}
A finite group preserves a positive form by averaging. Conversely, at almost all finite places a finite generating set and its inverses are integral. At the remaining finite places Theorem~\ref{thm:places} gives uniform bounds. All entries of all image matrices thus lie in one fractional ideal of~$K$. Their absolute values are bounded at every archimedean embedding by the invariant positive forms. The diagonal embedding of the ideal is a lattice, so only finitely many entries are possible.
\end{proof}

To prove Theorem~\ref{thm:places}, we use symmetric differentials to detect unbounded monodromy. Appendix~\ref{sec:geometry} constructs a projective cover on which the braid local systems extend. Appendix~\ref{sec:building} constructs the detecting tensors and proves their compatibility with restriction to a boundary divisor. Appendix~\ref{sec:collision} uses collisions of points with the same idempotent label to prove that all these tensors vanish.

\section{Configuration spaces and finite covers}\label{sec:geometry}
The pure braid representations are semisimple by Godfard's theorem~\cite[Theorem~1.1]{God}. They factor through a quotient in which a common positive power of each twist about a separating circle is trivial~\cite[Remark~2.7 and the end of~\S 2]{God}. Such a twist is the full twist on the enclosed block of strands. These assertions pass from simple labels to direct sums.

Restriction to a finite-index subgroup preserves semisimplicity since the identity component of the algebraic monodromy group is unchanged. Semisimplicity also persists over the completions used below. Indeed, the algebra spanned by the image is finite-dimensional and semisimple, hence separable in characteristic zero.

For~$n\ge3$, write~$M_n=\M_{0,n+1}$ and~$L_n=\overline{\M}_{0,n+1}$, with the last point at~$\infty$. Normalizing the first two points gives
\begin{equation*}
 \Conf_n(\CC)\simeq\CC\times\CC^*\times M_n,\qquad
 P_n\simeq\ZZ\times\pi_1(M_n)\,.
\end{equation*}
The~$\ZZ$ factor is the full twist. Restrict to the indicated section. This restriction is semisimple because each irreducible constituent has scalar central action. Changing the section, including after permuting the labels, changes the representation only by a commuting finite central-image correction. Such corrections disappear on a common finite cover.

The boundary of~$L_n$ has simple normal crossings. Its divisors~$D_I$ are indexed by subsets of the finite labels with~$2\le |I|\le n-1$. The open part of~$D_I$ is the product~$M_{|I|}\times M_{n-|I|+1}$, with~$M_2$ a point. Its factors parametrize the cluster and the outer configuration. We use the standard genus-zero boundary description of~\cite{Keel}.

\begin{lemma}[A simultaneous cover]\label{lem:cover}
For any integer~$e\ge1$ there is a smooth connected projective finite cover~$f:Y\to L_n$, Galois and \'etale above~$M_n$, which locally at a boundary point takes~$e$-th roots of all the local boundary coordinates independently. If~$e$ is divisible by all meridian orders of a given finite collection of representations, their pullbacks extend to local systems on~$Y$.
\end{lemma}
\begin{proof}
Take the connected cover corresponding to the kernel of~$\pi_1(M_n)\to H_1(M_n,\ZZ/e)$ and normalize~$L_n$ in its function field. Pairwise linking numbers identify~$H_1(P_n,\ZZ)$ with~$\ZZ^{\binom n2}$, with basis~$b_{ij}$, and the full twist has vector~$v_{[n]}$, where~$v_I=\sum_{i<j\in I}b_{ij}$. Thus~$H_1(M_n,\ZZ)$ is the quotient by~$v_{[n]}$, and the meridian of~$D_I$ has class~$v_I$ in this quotient. These descriptions follow by winding the differences of point coordinates about zero.

At an intersection the sets~$I$ are nested or disjoint. Adjoin the root~$[n]$ and all singleton leaves. For every nonsingleton vertex choose a pair of leaves in two different children. On the selected pair coordinates the vectors~$v_I$, including that of the root, have a triangular minor with diagonal ones, in an ordering by inclusion. They span a direct summand. After quotienting by the root and reducing modulo~$e$, the local meridians are therefore independent of order~$e$. The connected components of the restricted cover of a punctured coordinate polydisk are the independent power maps. Their normal fillings are smooth polydisks. This also proves extension since every lifted meridian acts trivially. Projectivity follows from finiteness.
\end{proof}

\begin{lemma}[Boundary restriction]\label{lem:boundary}
Set~$k=|I|$ and~$B=\prod_{i\in I}X_i$ in a fixed order. In a punctured normal tube over~$D_I^\circ$, the monodromy is given by the commuting actions of the inner~$P_k$ and the outer~$P_{n-k+1}$ with color~$B$ at the cluster point, up to a finite central correction. For a pair collision, on a component above~$D_I$ the extended local system on the open stratum thus agrees, after a common finite cover, with the outer system with the two colors multiplied.
\end{lemma}
\begin{proof}
Reorder the strands by a fixed colored braid. Use outer positions~$q$ and inner positions~$w_i$, placing the cluster at~$q_0+t w_i$. Normalize each configuration by two of its points. Generators of the two base fundamental groups lift by taking~$t$ sufficiently small along each loop. Together with a circle in~$t$ they generate the tube group, by the homotopy sequence of the punctured normal bundle. The latter circle acts by the inner full twist. Outer motions translate the cluster without turning its internal frame. The hexagon axioms identify these motions with the braiding of~$B$, which commutes with inner endomorphisms by naturality. Changes of frame contribute powers of the inner full twist and global normalization contributes powers of the total full twist. Both commute with these actions and have finite image. For a pair the inner group is cyclic with finite image.

Over a component above the open divisor, the punctured tube is a finite cover of the original tube. Filling its meridian gives the restriction of the extended system. More explicitly, on~$D_I^\circ$ one may choose affine normalizations on each factor and use the above~$t$ as normal parameter, allowing its radius to vary. A section with small positive~$t$ lifts on a finite cover of the stratum. It computes the restriction by radial contraction upstairs. Passing to a further finite cover kills the commuting corrections. The inclusion of the open stratum in a complete lifted divisor induces a surjection on fundamental groups, so the extended local system there is determined by this restriction.
\end{proof}

\section{Spectral differentials at finite places}\label{sec:building}
Fix a nonarchimedean completion~$F=K_v$ with its normalized additive valuation. We use this same valuation for all ranks. Throughout this section~$Y$ is a smooth complex projective variety. We need to restrict a spectral differential to a divisor even when the entire divisor lies in the singular set of the map to the building.

\begin{lemma}[Spectral power sums]\label{lem:power}
Let~$\rho$ be a semisimple~$F$-local system of rank~$b$ on~$Y$. There are holomorphic tensors
\begin{equation*}
 p_j(\rho)\in H^0(Y,\Sym^j\Omega_Y^1),\qquad j\ge1\,,
\end{equation*}
additive on direct sums, invariant under isomorphism, and compatible with dominant generically finite pullback between smooth projective varieties. For a smooth divisor~$i:E\hookrightarrow Y$ they satisfy
\begin{equation}\label{eq:divisor}
 i^*p_j(\rho)=p_j(i^*\rho)\,.
\end{equation}
Here the pullback evaluates only on tangent vectors to~$E$. Vanishing of all the~$p_j$ is equivalent to relative compactness of the image.
\end{lemma}

\begin{proof}
For rank zero take the zero tensors. We first recall why pullback to a smooth projective variety preserves semisimplicity in this setting. The finitely many generator matrices descend to a finitely generated field of characteristic zero, which embeds in~$\CC$. Over~$\CC$ the claim follows by pulling back a pluriharmonic metric~\cite{Cor,Sim}. It transfers back to~$F$ because semisimplicity of the finite-dimensional algebra spanned by the image can be checked after field extension in characteristic zero.

\smallskip\noindent\emph{Construction.}
Pass to a normal finite \'etale cover on which the Zariski closure~$G$ of the image is connected. It is reductive by semisimplicity. Deng and Mese~\cite[Theorem~A(i)]{DM} give an equivariant pluriharmonic map from the universal cover to the enlarged Bruhat--Tits building of~$G(F)$. The logarithmic growth condition is automatic on a compact base.

Use Landvogt's equivariant toral embedding~\cite{Land}, as recalled in~\cite[\S 1.2.1]{KP}, into the enlarged building of~$\GL_b(F)$. Give the latter the Euclidean metric in norm coordinates and the former the induced invariant metric. This amounts to choosing the scales on the irreducible factors and the metric on the Euclidean factor. The embedding is isometric with closed convex image. Nearest point projection does not increase energy, so a minimizing map on a holomorphic disk remains minimizing in the larger building. Write~$u$ for the resulting map. Since apartments map into apartments,~$u$ is locally apartment-valued away from the inverse image of a proper algebraic subset~\cite[Theorem~A(iv)]{DM}.

In an apartment with real norm coordinates~$u_1,\ldots,u_b$, set
\begin{equation}\label{eq:power}
 p_j=\sum_{a=1}^b (\partial u_a)^{\odot j}\,.
\end{equation}
On overlaps, a change of apartment permutes the differentials. Pluriharmonicity makes them holomorphic on the regular locus. Local Lipschitz regularity~\cite[Theorem~1.6]{DM} bounds the coefficients of~\eqref{eq:power}, so the removable singularities theorem extends these tensors across the exceptional set.

\smallskip\noindent\emph{Independence and functoriality.}
For a fixed representation into~$\GL_b(F)$, two equivariant pluriharmonic maps differ locally by translations in common apartments near almost every point~\cite[Theorem~B]{DM}. This comparison requires no density assumption in~$\GL_b$. The power sums therefore agree almost everywhere and hence everywhere. Comparing on a common normal finite \'etale cover gives independence of all auxiliary choices and invariance under deck transformations. Thus the tensors descend to~$Y$. An isomorphism of representations acts by a change of frame in the building, leaving the power sums unchanged.

The pulled-back map is pluriharmonic by~\cite[Theorem~A(iii)]{DM} and the same convex projection argument. Comparison in the ambient general linear building now gives compatibility with dominant generically finite pullback on the dense open set where the map of varieties is \'etale and the original building map is regular. Holomorphicity gives equality everywhere. For a direct sum, the orthogonal sum of norms embeds the product of the two buildings as a convex subspace, isometrically for the product metric. Its apartment coordinates concatenate the two lists, giving additivity by the same uniqueness theorem.

\smallskip\noindent\emph{Tangential restriction.}
If~$E$ meets the regular locus in a dense open set,~\eqref{eq:divisor} follows there by differentiating in apartment coordinates and comparing with the restricted representation. It remains to treat a component contained in the exceptional set. After the auxiliary \'etale cover, choose an open piece of this component disjoint from the other components of the exceptional set. On a small polydisk~$B$ the map is then regular off~$E=\{z_1=0\}$. Suppress the central Euclidean factor of the enlarged building for the following apartment argument, keeping its coordinate unchanged. Choose a point of~$E$ where the dimension of the open simplex containing the image is maximal on the piece under consideration. Write~$e$ for this simplex. After shrinking,~$u(E\cap B)$ lies in~$e$ and~$u(B)$ lies in its open star. Indeed, a simplex meeting a sufficiently small neighborhood of an interior point of~$e$ contains~$e$ in its closure. The building is locally finite.

For fixed~$t\ne0$, consider the tangential polydisk~$z_1=t$. Every local apartment for the map on this slice contains~$e$, since it is a subcomplex meeting the open star of~$e$. Identify each with a fixed apartment through~$e$ by an apartment isomorphism fixing~$e$ pointwise. On a connected overlap, the apartment intersection axiom lets us align the two coordinate maps by an affine Weyl isometry fixing~$e$ pointwise. Continue a coordinate germ in this way along paths in the slice. Its continuation is unique by real analyticity, even if the aligning isometry is nonunique. Simple connectivity and the monodromy theorem give a single-valued development~$U_t$ on the slice with pluriharmonic coordinates. The central Euclidean coordinate is unchanged.

Let~$U_0$ be the restriction to~$E$ in the fixed apartment, including the central coordinate. Its coordinates are pluriharmonic by the pullback assertion above, since its image lies in this apartment and the apartment is convex. By~\cite[Theorem~B]{DM} these coordinates give the power sums of the restricted system. All alignments fix the face pointwise. On any smaller polydisk we therefore have
\begin{equation*}
 \|U_t(z')-U_0(z')\|
 =d\big(u(t,z'),u(0,z')\big)\le C|t|\,.
\end{equation*}
The difference is coordinatewise harmonic in the tangential variables. Interior gradient estimates give convergence of the tangential derivatives on still smaller polydisks. No consistent choice of developments for different~$t$ is required. Taking symmetric power sums and using the holomorphic extension already proved yields~\eqref{eq:divisor} on this open piece, hence on the whole component. Equality descends from an auxiliary finite cover.

\smallskip\noindent\emph{Compactness.}
If the power sums vanish, Newton's identities evaluated on each tangent vector give~$\partial u_a=0$ in the regular charts. The map is constant by local Lipschitz regularity and vanishing differential almost everywhere. A fixed point in the enlarged building has compact stabilizer. Conversely, a relatively compact image fixes a point, and the constant map gives zero power sums. These properties pass between a group and a finite-index subgroup.
\end{proof}

\section{Colliding equal idempotents}\label{sec:collision}
Fix~$W$ and~$j\ge1$. Apply Lemma~\ref{lem:power} to the extended local systems on the covers of Lemma~\ref{lem:cover}. The tensors descend on the interior to~$M_n$ by deck invariance. Passing to a common multiple of the ramification orders compares any two such covers. Pull the tensors back to~$\Conf_n(\CC)$ and denote them by~$\mathcal P_n(X_1,\ldots,X_n)$. For~$n=2$ the moduli space is a point and we set~$\mathcal P_2=0$. We need three properties.
\begin{enumerate}
\item Direct-sum additivity gives multilinearity in the input classes in~$A=K_0(\C)\otimes_{\ZZ}\CC$. Simultaneously permuting the colors and the points gives equivariant tensors.
\item Each tensor is invariant under simultaneous affine transformations of the coordinates~$x_i$. It vanishes on insertion of either~$\sum_i\partial_i$ or~$\sum_i x_i\partial_i$, where~$\partial_i=\partial/\partial x_i$.
\item A coefficient whose indices omit~$a,b$ extends across~$x_a=x_b$ away from the other diagonals. There it equals the corresponding coefficient with~$X_a,X_b$ replaced by their product in~$A$.
\end{enumerate}
For the first assertion, a permutation can change the normalization of the configuration by a finite central correction. This disappears on a common finite cover as in Appendix~\ref{sec:geometry}. The second assertion follows from the quotient by the affine group.

For the third, normalize by two points that remain distinct, using at most one of the colliding pair. A local equation for the divisor is~$t=(x_b-x_a)g(x)$ for a nowhere vanishing holomorphic function~$g$. If~$i\notin\{a,b\}$, then~$\partial_i t=t\,\partial_i g/g$. On the cover~$t=s^e$, the lifted vector field has normal component~$s\,\partial_i g/(eg)$, which vanishes on the divisor. The contracted tensor upstairs is holomorphic and bounded locally. Its descent on the punctured chart therefore extends, with value given by the tangential contraction in Lemma~\ref{lem:power}.

Lemma~\ref{lem:boundary} identifies this with the tensor for the multiplied color. For comparison, the lifted divisor maps finitely to the compactified outer moduli space. Take a common finite cover of its open stratum on which the systems agree, normalize the compactifications and resolve if needed. The extended systems agree there by surjectivity of the fundamental group of the open subset. Pullback of the tensors can be compared generically where the maps are \'etale. The identity theorem gives equality on the entire ordinary pair stratum, first for genuine objects and then by multilinearity.

\begin{lemma}[Unused coordinates]\label{lem:unused}
Any coefficient~$\mathcal P_n(\partial_{i_1},\ldots,\partial_{i_j})$ is independent of every~$x_a$ absent from its list of indices.
\end{lemma}
\begin{proof}
The commutative fusion algebra~$A$ is a product of copies of~$\CC$. Indeed, multiplication by the dual of a simple object is adjoint to multiplication by that object in the orthonormal simple basis. Thus the commuting multiplication operators are normal. Since the primitive idempotents span~$A$, it suffices to give the unused point an idempotent color~$p$.

Keep all other points fixed, and in a disk disjoint from them let~$F_1(z)$ denote the coefficient with that single point. Replace it by two, then three, points of color~$p$, obtaining~$F_2(z,w)$ and~$F_3(z,w,t)$ with the same list of tangent indices. These functions are symmetric in the displayed variables. They extend holomorphically across ordinary pair diagonals. The remaining triple diagonal is removable by Hartogs' theorem in the three variables. Equivalently one can apply removability on the full coordinate chart before fixing the other points. Since~$p^2=p$, the collision identities are
\begin{equation*}
 F_3(z,z,w)=F_2(z,w),\qquad F_2(z,z)=F_1(z)\,.
\end{equation*}
At the triple diagonal the three partial derivatives of~$F_3$ have a common value~$c$. The first identity gives derivatives~$2c$ and~$c$ for~$F_2$ on its diagonal. Symmetry forces~$c=0$. The second identity now gives~$F_1'(z)=0$, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:places}]
Fix~$j-1$ indices~$I$ and write~$q_l=\mathcal P_n(\partial_I,\partial_l)$. By horizontality,
\begin{equation}\label{eq:horizontal}
 \sum_l q_l=0,\qquad \sum_l x_l q_l=0\,.
\end{equation}
If~$a$ is absent from~$I$, then all~$q_l$ with~$l\ne a$ are independent of~$x_a$ by Lemma~\ref{lem:unused}. Both~$q_a$ and~$x_aq_a$ are therefore independent of~$x_a$. Hence~$q_a=0$. This proves vanishing of any coefficient in which some index occurs once. Induct on the multiplicity of a specified index~$a$. If~$a$ occurs~$r\ge2$ times, delete one occurrence to form~$I$. Every~$q_l$ with~$l\ne a$ contains~$a$ exactly~$r-1$ times and vanishes by induction. The first identity of~\eqref{eq:horizontal} gives~$q_a=0$.

Thus every power sum vanishes on the interior, hence on the projective cover by holomorphicity. Lemma~\ref{lem:power} gives boundedness on a finite-index subgroup of~$\pi_1(M_n)$. The finitely many cosets and the finite image of the central full twist preserve boundedness on~$P_n$. The two-strand case follows from finite twist order, and~$P_1$ is trivial. For tensor powers the permutation quotient is finite. Powers of each matrix and its inverse are bounded at all finite places, so each eigenvalue has absolute value one at every finite place in a splitting field. This is precisely the algebraic-unit assertion.
\end{proof}

\begin{remark}
For a representation of rank~$b$ on~$n$ strands the proof uses only the first~$b$ power sums, since these suffice for Newton's identities. The duplication argument uses those same orders on~$n+1$ and~$n+2$ strands. The finite-place bounds also yield a stable full~$\mathcal O_K$-lattice. Indeed, all translates of a reference lattice lie in one fractional lattice, so their sum is finitely generated.
\end{remark}
\pdfbookmark[1]{References}{references}

\end{document}